\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\textnormal{doi:#1}}}

\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\Var}{\operatorname{Var}}
\title[Disk discrepancy at integer radii]{The average positive error for integer dilates of the disk: a conjecture of Kalinin, Lupercio and Shkolnikov}
\author{Y. T. Miah}
\date{25 December 2026}
\hypersetup{pdftitle={The average positive error for integer dilates of the disk: a conjecture of Kalinin, Lupercio and Shkolnikov},pdfauthor={Y. T. Miah}}
\begin{document}
\raggedbottom
\begin{abstract}
For the origin-centered unit disk, Kalinin, Lupercio and Shkolnikov
asked whether the average positive lattice-point error over the first
$N$ integer dilates is $o(\sqrt N)$. We show instead that it is
asymptotic to $c\sqrt N$ for an explicit $c>0$. The constant is
two thirds of the expected positive part of the normalized discrepancy
law: sampling at integer radii fixes the perfect-square Fourier block
at a negative value, but both tails of the remaining random series
are unbounded. The law is Bartosiak's single-radius marginal, and
his proof already bounds frequency blocks over all integer radii
before imposing its prime restriction. We adapt those estimates and
give a direct integer-interval argument. For $0<\eta<1/2$ fixed, on
all intervals in $[T,2T]$ of length at least $T^{1/2+\eta}$ we give
a quantitative comparison for Lipschitz tests, a power saving for
the second moment, and a remainder in the positive-part average. Quantitative
convergence for both tests persists whenever the length divided by
$\sqrt T(\log T)^\nu$ tends to infinity, for any fixed $\nu>7/2$. We obtain no pointwise
bound for the Gauss circle problem.
\end{abstract}
\maketitle
\section{Introduction}

Let
\[
 E(n)=\#\{(a,b)\in\Z^2:a^2+b^2\le n^2\}-\pi n^2,
 \qquad Y_n=\frac{E(n)}{\sqrt n}
 \quad(n\ge1).
\]
The normalization by $\sqrt n$ is natural for the oscillating error in
the circle problem. Sampling only integer radii changes that oscillation
in a specific way: the Fourier terms whose squared frequencies are
perfect squares become constant. They create a negative mean, but they
do not eliminate positive values on the same scale.

Kalinin, Lupercio and Shkolnikov \cite[\S6.5, p.~42]{KLS} predict
that replacing negative values of $E(n)$ by zero should give an
average $o(\sqrt N)$ over $1\le n\le N$. Corollary~\ref{cor:positive}
instead gives a strictly positive leading constant at scale $\sqrt N$
for the origin-centered unit disk. To identify the constant one must
take the positive part \emph{before} averaging: the signed mean alone
does not determine it.

We first describe the limiting law. Write $r_2(k)$ for the number of
signed ordered representations of $k$ as a sum of two integer squares.
For squarefree $d\ge2$, let $U_d$ be independent uniform variables on
the circle $\T=\R/\Z$. Put
\begin{align}
 b&=-\frac1{\pi\sqrt2}\sum_{j\ge1}\frac{r_2(j^2)}{j^{3/2}},
 \label{eq:mean}\\
 G_d(u)&=\frac1{\pi d^{3/4}}
       \sum_{j\ge1}\frac{r_2(dj^2)}{j^{3/2}}
                 \cos(2\pi ju-3\pi/4),\label{eq:block}\\
 Y&=b+\sum_{\substack{d\ge2\\d\text{ squarefree}}}G_d(U_d).
 \label{eq:random-law}
\end{align}
The series defining each $G_d$ converges absolutely and uniformly. The
outer series in \eqref{eq:random-law} converges in $L^2$. These facts,
including the stated moments below, are proved in
Section~\ref{sec:law}.

\begin{theorem}\label{thm:law}
Fix $0<\eta<1/2$. For every interval $J$ of consecutive positive integers
contained in $[T,2T]$, write $H=|J|$, and restrict to
$H\ge T^{1/2+\eta}$. As $T\to\infty$, the empirical distributions of
$(Y_n)_{n\in J}$ converge weakly to the law of $Y$, uniformly in the
location of $J$. More precisely, for every fixed Lipschitz function
$\varphi:\R\to\R$,
\begin{equation}\label{eq:lipschitz-limit}
 \sup_J\left|
 \frac1H\sum_{n\in J}\varphi(Y_n)-\E\varphi(Y)
 \right|\longrightarrow0,
\end{equation}
and
\begin{equation}\label{eq:second-limit}
 \sup_J\left|
 \frac1H\sum_{n\in J}Y_n^2-\E Y^2
 \right|\longrightarrow0.
\end{equation}
The mean and variance are
\begin{equation}\label{eq:moments}
 \E Y=b<0,\qquad
 \Var(Y)=\frac1{2\pi^2}
   \sum_{\substack{k\ge1\\k\text{ not a square}}}
                   \frac{r_2(k)^2}{k^{3/2}}.
\end{equation}
The support of the law is unbounded in both directions.
\end{theorem}

For $x\in\R$, put $x_+=\max(x,0)$. The positive part is itself a
Lipschitz test, so the theorem gives a positive average even on the
shorter intervals in its statement.

\begin{corollary}\label{cor:positive}
One has $0<\E(Y_+)<\infty$ and
\begin{equation}\label{eq:positive-asymptotic}
 \frac1N\sum_{1\le n\le N}E(n)_+
     \sim\frac23\E(Y_+)\sqrt N.
\end{equation}
The signed average satisfies
\begin{equation}\label{eq:signed-asymptotic}
 \frac1N\sum_{1\le n\le N}E(n)
      =\frac{2b}{3}\sqrt N+o(\sqrt N).
\end{equation}
The additive error in \eqref{eq:positive-asymptotic} is
\[
 O\left(\sqrt N\,\frac{(\log\log\log N)^{1/4}}{(\log\log N)^{3/4}}\right)
 \qquad(N\to\infty).
\]
For the signed average \eqref{eq:signed-asymptotic} the additive error
is $O_\epsilon(N^\epsilon)$ for every $\epsilon>0$.
The two leading constants and the orders of the remainders are
unchanged if boundary points are excluded or counted with weight $1/2$.
\end{corollary}

Limiting distributions for the circle error at a continuously varying
radius are classical: Bleher, Cheng, Dyson and Lebowitz
\cite[Theorem 3.6]{BCDL} allow a fixed centre and a radius sampled with
a density. Lamzouri \cite[preprint, \S1.3 and \S6.2]{Lamzouri}
treats their distribution quantitatively using the corresponding random
Fourier series. The squarefree grouping in \eqref{eq:random-law} is the
same natural grouping, but integer radii freeze the $d=1$ coordinate.
The main analytic issue here is to justify truncation along those radii,
uniformly on the intervals in Theorem~\ref{thm:law}. Furuya's discrete
averages \cite[(1.2), (1.7), Theorems 1--2]{Furuya} concern the usual
circle error $P(m)$ at an integer \emph{squared} radius $m$; the present
sequence is $P(n^2)/\sqrt n$.

A closer comparison is Bartosiak's preprint
\cite[Theorem 3 and Appendix~A]{Bartosiak}. It treats several disks at
radii $p\sqrt a$ with a common prime $p\equiv3\pmod4$. For $a=1$
his random variable $W_1$ is exactly $Y$: in both series the $d=1$
phase equals zero, and all other squarefree phases are independent.
There is overlap in the proof as well. Before restricting to primes,
his Appendix~A.4 bounds the mean square over all integer radii in
a dyadic interval, using the radical-spacing count of Appendix~A.3.
Thus neither the random series nor the basic full-dyad mean-square
argument is new here. In the companion formalization
\cite{BartosiakBlocks} the intermediate integer-block estimate is
explicitly separate from the subsequent prime restriction. The prime
theorem alone does not imply a moving-interval limit. Its proof,
however, contains the estimates for such a limit. One may change the
upper cutoff in Appendix~A.1 and use the geometric-sum argument of
Appendix~A.4 on the required interval. Likewise the Fourier decay
established in the proof of its Lemma~5 already gives both unbounded
tails. We spell out these implications in
Sections~\ref{sec:approximation} and~\ref{sec:consequences}; an
alternative uses the published estimates of Popov and
El-Baz--Marklof--Vinogradov. Our purpose is the explicit application
to the positive-error conjecture of \cite{KLS} and a direct proof,
not the introduction of a different random series.
 
We give a self-contained spacing argument in
Section~\ref{sec:spacing}. A stronger bound follows from the pair
correlation theorem of El-Baz, Marklof and Vinogradov \cite{EMV}; the
precise comparison is given there. Section~\ref{sec:approximation}
uses this estimate to prove a uniform mean-square approximation by
finite Fourier sums. Section~\ref{sec:law} identifies their law and
passes to the limit. The last section proves the support assertion and
the averaged consequences. Proposition~\ref{prop:rate} makes the
moving-interval comparison quantitative, with an absolute error
uniform over the unit Lipschitz ball. Corollary~\ref{cor:polylog-window}
extends both quantitative comparisons to lengths
$H/(\sqrt T(\log T)^\nu)\to\infty$ for each fixed $\nu>7/2$ by combining
spacing moments of orders below three with Shiu's short-interval
theorem for the two-squares function.

Throughout, $e(t)=\exp(2\pi it)$, and $\|t\|$ denotes distance to the
nearest integer. Constants in $\ll_\epsilon$ may depend on the fixed
positive number $\epsilon$. In statements uniform over intervals, the
parameter $\eta$ is fixed first; dependence on a test function is
specified explicitly.

\section{Spacing of square roots modulo one}\label{sec:spacing}

The relevant separation is on the circle. Distinct squares, for example,
have exactly the same fractional part, and must be retained in any
estimate used for integer radii.

\begin{lemma}\label{lem:spacing}
For $K\ge1$ and $0<\delta\le1/2$,
\begin{equation}\label{eq:spacing}
 \#\{(k,l)\in\Z^2:K\le k,l<2K,
                    \ \|\sqrt k-\sqrt l\|\le\delta\}
 \ll_\epsilon K^\epsilon(K+\delta K^2).
\end{equation}
\end{lemma}

\begin{proof}
By symmetry, suppose $k\ge l$, and choose a nearest nonnegative integer
$r$ to $\sqrt k-\sqrt l$. When $r=0$, the identity
$k-l=(\sqrt k-\sqrt l)(\sqrt k+\sqrt l)$ gives
$O(K(1+\sqrt K\delta))$ possibilities. Otherwise
$1\le r\ll\sqrt K$. Put
\[
 z=k-l-r^2,\qquad D=z^2-4r^2l.
\]
Writing $\sqrt k-\sqrt l=r+t$, where $|t|\le\delta$, gives
\[
 |z-2r\sqrt l|\ll\sqrt K\delta,
 \qquad |z|\ll r\sqrt K,
 \qquad |D|\ll rK\delta.
\]
For fixed $r,z,D$, the pair is determined by
$l=(z^2-D)/(4r^2)$ and $k=l+r^2+z$.
If $D=0$, then $2r\mid z$, so there are $O(\sqrt K)$ choices for
$z$ at each $r$. Summing over $r$ gives $O(K)$. This count includes
the resonant pairs of distinct squares.

For $D\ne0$, we use the congruence
\begin{equation}\label{eq:root-congruence}
 z^2\equiv D\pmod{4r^2}.
\end{equation}
For every positive integer modulus $q$ and integer $a$, the number of
solutions of $z^2\equiv a\pmod q$ is
\begin{equation}\label{eq:root-count}
 \ll_\epsilon q^\epsilon(a,q)^{1/2}.
\end{equation}
Here is a prime-power verification. If $p^e\mid a$, there are
$p^{\lfloor e/2\rfloor}$ solutions modulo $p^e$. If
$v_p(a)<e$, the valuation must be even, say $2h$, and division by
$p^{2h}$ leaves a unit square-root congruence. It has at most two
solutions at an odd prime and at most four at $2$, with $p^h$ lifts.
The unit bound follows by comparing a root to a fixed one and factoring
their difference of squares; at $2$ the two factors have greatest common
divisor dividing $2$. The Chinese remainder theorem, with the usual
divisor bound to absorb the factors at distinct primes, proves
\eqref{eq:root-count}.

We also have, for $B>0$,
\begin{equation}\label{eq:gcd-average}
 \sum_{1\le |a|\le B}(a,q)^{1/2}
 \le2\sum_{d\mid q}\sqrt d\,\lfloor B/d\rfloor
 \ll_\epsilon Bq^\epsilon.
\end{equation}
Indeed, the middle expression is at most
$2B\sum_{d\mid q}d^{-1/2}$, and this divisor sum is
$O_\epsilon(q^\epsilon)$. In particular, there is no extra constant
term when $B<1$: the sum is then empty.

The range $|z|\ll r\sqrt K$ contains
$O(1+\sqrt K/r)=O(\sqrt K/r)$ periods modulo $4r^2$.
Apply \eqref{eq:root-count} and \eqref{eq:gcd-average} to
\eqref{eq:root-congruence}, with $q=4r^2$ and $B\ll rK\delta$.
After reducing the auxiliary divisor exponents if necessary, the number
at a fixed $r$ is
\[
 O_\epsilon\bigl((\sqrt K/r)(rK\delta)K^\epsilon\bigr)
   =O_\epsilon(K^{3/2+\epsilon}\delta).
\]
There are $O(\sqrt K)$ possible $r$. Together with the $r=0$ and
$D=0$ terms, this proves \eqref{eq:spacing}.
\end{proof}

\begin{remark}\label{rem:known-spacing}
The factor $K^\epsilon$ is unnecessary in \eqref{eq:spacing}.
Theorem 1 of El-Baz--Marklof--Vinogradov \cite{EMV} implies the stronger
bound $O(K+\delta K^2)$. To see the consequence, first omit squares and
partition the circle into $O(K)$ equal intervals. Their pair correlation
theorem bounds the number of pairs at distance $O(1/K)$ by $O(K)$.
Thus, if $b_i$ are the occupancies of these intervals, then
$\sum_i b_i^2=O(K)$. Restoring the $O(\sqrt K)$ squares adds them
all at zero and preserves this bound, by Cauchy's inequality. Pairs at
distance at most $\delta$ lie in $O(1+\delta K)$ possible cyclic
shifts of the bins. Each shift contributes at most $\sum_i b_i^2$,
again by Cauchy's inequality. This gives the asserted stronger estimate.
The elementary proof above is included because its weaker form suffices
for the mean-square approximation below. Compare also the discriminant
count in \cite[Appendix~A.3, (12)]{Bartosiak}, where the dyadic
parameter measures $\sqrt k$ rather than $k$ and the integral
frequencies are treated separately.
\end{remark}

\begin{lemma}\label{lem:mean-square}
Let $(a_k)$ be supported on the integers in $[K,2K)$, with
$|a_k|\le A K^{-3/4}$. For any $H$ consecutive integers $n$,
\begin{equation}\label{eq:mean-square}
 \frac1H\sum_n\left|\sum_k a_ke(n\sqrt k)\right|^2
 \ll_\epsilon A^2K^\epsilon
    \left(K^{-1/2}+\frac{K^{1/2}\log(2H)}H\right).
\end{equation}
The bound is independent of the starting integer.
\end{lemma}

\begin{proof}
Expand the square. The normalized geometric sum belonging to a pair
$k,l$ has modulus at most
\[
 \min\left(1,\frac1{2H\|\sqrt k-\sqrt l\|}\right),
\]
with value $1$ when the denominator vanishes. The pairs at distance at
most $1/H$ contribute, before multiplication by $A^2K^{-3/2}$,
$O_\epsilon(K^\epsilon(K+K^2/H))$. For the remaining pairs,
split the distances into the ranges
$2^j/H<\|\sqrt k-\sqrt l\|\le2^{j+1}/H$, up to $1/2$.
Use \eqref{eq:spacing} at the larger endpoint and the weight
$O(2^{-j})$. Summing the terms containing $K$ is a geometric sum;
those containing $K^2/H$ cost $O(\log(2H))$. This proves
\eqref{eq:mean-square} for $H\ge3$. The cases $H=1,2$ follow
from the trivial bound on the inner sum.
\end{proof}

We will apply this lemma to one complex exponential sum and then take
its real part. This avoids any need for a separate estimate involving
$\|\sqrt k+\sqrt l\|$.

\section{Uniform mean-square approximation}\label{sec:approximation}

For $M\ge1$, define the finite sum
\begin{equation}\label{eq:finite-sum}
 Y_n^{[M]}=\frac1\pi\sum_{1\le k\le M}
              \frac{r_2(k)}{k^{3/4}}
              \cos(2\pi n\sqrt k-3\pi/4).
\end{equation}
For a sequence $a=(a_n)$ on a finite integer interval $J$, write
\[
 \|a\|_{2,J}=\left(\frac1{|J|}\sum_{n\in J}|a_n|^2\right)^{1/2}.
\]
The following approximation is the link between the actual disk count
and the random series.

\begin{proposition}\label{prop:approximation}
With $\eta$ and the intervals $J$ as in Theorem~\ref{thm:law},
\begin{equation}\label{eq:uniform-tail}
 \lim_{M\to\infty}\ \limsup_{T\to\infty}\
       \sup_J\|Y-Y^{[M]}\|_{2,J}=0.
\end{equation}
On the left, $Y$ denotes the sequence $(Y_n)$, not the limiting random
variable.
\end{proposition}

\begin{proof}
Choose a nonnegative radial function $\rho\in C_c^\infty(\R^2)$,
supported in the unit disk, with integral one. Put
\[
 \lambda=T^{-1/2-\eta/2},\qquad
 \rho_\lambda(x)=\lambda^{-2}\rho(x/\lambda).
\]
Let $D_n$ be the closed disk of radius $n$, and smooth its indicator by
convolution with $\rho_\lambda$. The smoothed value agrees with the
indicator outside the annulus of radii $n-\lambda,n+\lambda$.
Consequently the change in the lattice count is bounded by
\[
 \sum_{(n-\lambda)^2\le k\le(n+\lambda)^2}r_2(k).
\]
The two-squares identity
\begin{equation}\label{eq:two-squares}
 r_2(k)=4\sum_{d\mid k}\chi_4(d)
\end{equation}
implies $r_2(k)\ll_\epsilon k^\epsilon$. Here $\chi_4$ is zero
on even integers and is $1,-1$ on integers congruent to $1,3$ modulo
$4$, respectively. One can also obtain the identity directly from
factorization in $\Z[i]$: a split prime of exponent $a$ gives $a+1$
choices, an inert prime must have even exponent and gives one choice,
the ramified prime gives one choice, and there are four units.
The annulus therefore contributes, after division by $\sqrt n$,
\begin{equation}\label{eq:annulus-error}
 O_\epsilon\bigl(T^{-1/2+\epsilon}(1+T\lambda)\bigr)=o(1)
\end{equation}
uniformly for $T\le n\le2T$, provided $\epsilon$ is sufficiently
small relative to $\eta$.

Use the Fourier transform
$\widehat f(\xi)=\int_{\R^2}f(x)e(-x\cdot\xi)\,dx$.
The smoothed indicator is smooth with compact support, so Poisson
summation applies with an absolutely convergent transformed sum. The
zero-frequency term is $\pi n^2$. At a nonzero frequency of length
$r$, the disk transform is
\begin{equation}\label{eq:disk-transform}
 \widehat{\boldsymbol1_{D_n}}(\xi)
      =\frac n r J_1(2\pi nr)
      =\frac{\sqrt n}{\pi r^{3/2}}
           \cos(2\pi nr-3\pi/4)
        +O(n^{-1/2}r^{-5/2}).
\end{equation}
For completeness, the phase and the leading constant can be read from
the one-dimensional integral
\[
 2n^2\int_{-1}^1\sqrt{1-u^2}\,e(-nru)\,du.
\]
Near $u=1$ its amplitude, after removal of $2n^2$, is
$\sqrt2(1-u)^{1/2}+O((1-u)^{3/2})$; the other endpoint is its
reflection. Insert smooth endpoint cutoffs. The damped gamma integral
for the leading powers gives two conjugate terms, each with coefficient
\[
 2\sqrt2 n^2\Gamma(3/2)(2\pi nr)^{-3/2}
       =\frac{\sqrt n}{2\pi r^{3/2}},
\]
and phases $e(-nr+3/8)$ and $e(nr-3/8)$. Their sum is the leading
term in \eqref{eq:disk-transform}. The interior is handled by
integration by parts. For the endpoint remainder, split at distance
$(nr)^{-1}$ from the endpoint. The first piece is
$O((nr)^{-5/2})$ before the factor $n^2$; repeated integration by parts
on the larger dyadic pieces gives the same bound. This proves the error
in \eqref{eq:disk-transform} without needing further terms of the
Bessel expansion.

By radiality, write the transform of $\rho$ as
$\widehat\rho(\xi)=\widehat\rho_0(|\xi|)$. It is real,
$\widehat\rho_0(0)=1$, and for every $A>0$,
\begin{equation}\label{eq:rho-decay}
 |\widehat\rho_0(t)|\ll_A(1+|t|)^{-A}.
\end{equation}
After division by $\sqrt n$, the errors in
\eqref{eq:disk-transform} sum to $O(1/T)$, since
\[
 \sum_{m\in\Z^2\setminus\{0\}}|m|^{-5/2}<\infty.
\]
Together with \eqref{eq:annulus-error}, Poisson summation gives
\begin{equation}\label{eq:smoothed-formula}
 Y_n=\frac1\pi\sum_{k\ge1}
 \frac{r_2(k)}{k^{3/4}}\widehat\rho_0(\lambda\sqrt k)
       \cos(2\pi n\sqrt k-3\pi/4)+o(1),
\end{equation}
where the error is uniform on the dyad $[T,2T]$.

For each fixed $M$, replacing
$\widehat\rho_0(\lambda\sqrt k)$ by $1$ for $k\le M$ incurs
an error tending uniformly to zero. For $k>M$, divide the sum into
dyadic intervals $[K,2K)$, setting unwanted coefficients to zero in the
first such interval. Apply Lemma~\ref{lem:mean-square} to the positive
complex sign, then take a real part and use the triangle inequality for
$\|\cdot\|_{2,J}$. The divisor bound and \eqref{eq:rho-decay},
with auxiliary exponents absorbed into $\epsilon$, give
\begin{align}
 \|Y-Y^{[M]}\|_{2,J}
 &\ll o(1)+
 \sum_{\text{dyadic }K\gtrsim M}
 K^\epsilon(1+\lambda\sqrt K)^{-A}\notag\\
 &\hspace{4em}\times
 \left(K^{-1/4}+K^{1/4}\sqrt{\frac{\log(2H)}H}\right)
 \notag\\
 &\ll_{\epsilon,A}o(1)+M^{-1/4+\epsilon}
       +\lambda^{-1/2-2\epsilon}
                    \sqrt{\frac{\log(2H)}H}.
 \label{eq:tail-bound}
\end{align}
Take $0<\epsilon<1/4$ and then $A$ sufficiently large. The first
series is bounded by its initial scale. For the second, splitting at
$K=\lambda^{-2}$ gives
$\sum_KK^{1/4+\epsilon}(1+\lambda\sqrt K)^{-A}
\ll\lambda^{-1/2-2\epsilon}$.
Since $H\ge T^{1/2+\eta}$, its contribution is at most
\[
 O\bigl(T^{-\eta/4+(1+\eta)\epsilon}\sqrt{\log(3T)}\bigr),
\]
which tends to zero if $\epsilon<\eta/(4(1+\eta))$.
First let $T\to\infty$ at fixed $M$, uniformly over the allowed
intervals; then let $M\to\infty$. This proves
\eqref{eq:uniform-tail}.
\end{proof}

The two competing length scales in this calculation are explicit:
smoothing requires $\lambda\sqrt T=o(1)$ (up to a divisor factor),
while the off-diagonal bound requires $H\lambda\to\infty$ with
room for the divisor and logarithmic losses. The chosen $\lambda$
lies between these thresholds. The estimate includes the square frequencies. Removing them would
change the limiting mean. The interval-length condition is used in the
last term of \eqref{eq:tail-bound}; this argument makes no assertion
for a single radius.

\begin{remark}[What follows from existing estimates]
The short-interval approximation also follows from Popov's truncated
Voronoi formula \cite[Theorem~5, (5.1)--(5.2)]{Popov} and the
published spacing result in Remark~\ref{rem:known-spacing}. To see the
parameter ranges, put $L=\lceil T^{1+\eta}\rceil$. At squared radius
$x=n^2$, $T\le n\le2T$, Popov's remainder after division by $\sqrt n$
is
\[
 O_\epsilon\bigl(T^{1/2+\epsilon}L^{-1/2}
                   +T^{-1/2}L^\epsilon\bigr)=o(1)
\]
for sufficiently small $\epsilon>0$. A half-weight or a change at the
origin, if used in defining the count, alters the normalized sum by
$O_\epsilon(T^{-1/2+\epsilon})$. The finite main term is precisely
$Y_n^{[L]}$. Apply Lemma~\ref{lem:mean-square} using the stronger
spacing estimate of \cite{EMV} and sum its dyadic bounds from
$M$ to $L$. The resulting tail is bounded by
\[
 O_\epsilon\left(M^{-1/4+\epsilon}
       +L^{1/4+\epsilon}H^{-1/2}\sqrt{\log(2H)}\right).
\]
In the second term the power of $T$ before the $\epsilon$ loss is at
most $-\eta/4$. This proves \eqref{eq:uniform-tail} in the stated
order of limits. The two cited papers supply the truncation and the
spacing, respectively; neither is being credited with a positive-part
theorem for integer dilates.

One can also use the weighted spacing bound already displayed in
\cite[Appendix~A.3, (12)]{Bartosiak}, without the theorem of \cite{EMV}.
In the notation of that preprint let $K<\sqrt{k}\le 2K$.
After the square terms have been set aside, its Appendix~A.4 gives,
by the same geometric summation on any interval of $H$ integers,
\[
 \|I_K\|_{2,J}^2\ll_\epsilon
 K^{-1}\log^3(2K)+K^{1+\epsilon}H^{-1}\log(2H).
\]
The proof uses only the length of the interval; a fixed truncation
at its last frequency causes no loss in the nonnegative pair count.
The omitted square terms for $k>M$ have pointwise size
$O_\epsilon(M^{-1/4+\epsilon})$ by the divisor bound. Use the
cutoff $L$ above in the general formula quoted in that paper's
Appendix~A.1, instead of its prime-specific choice. Summing the
square roots of the displayed bounds for
$\sqrt M\ll K\ll\sqrt L$ yields the same vanishing tail.
This derivation is an adaptation of the estimates in the preprint,
not a specialization of its prime-sampling theorem.
\end{remark}

\section{Identification of the limiting law}\label{sec:law}

Every positive integer has a unique expression $k=dj^2$ with $d$
squarefree. The integer values of $n$ make the $d=1$ block in
\eqref{eq:finite-sum} constant, since
$\cos(2\pi nj-3\pi/4)=-1/\sqrt2$. The remaining blocks become
independent in the limit through elementary torus equidistribution.

\begin{lemma}\label{lem:radicals}
Let $d_1,\ldots,d_s>1$ be distinct squarefree integers. The numbers
$1$ and $\sqrt{d_i}$, $1\le i\le s$, are linearly independent over
$\mathbb Q$. Consequently, for every continuous function $F$ on
$\T^s$,
\begin{equation}\label{eq:torus-average}
 \frac1H\sum_{n=L+1}^{L+H}
 F(n\sqrt{d_1},\ldots,n\sqrt{d_s})
 \longrightarrow\int_{\T^s}F(u)\,du
\end{equation}
as $H\to\infty$, uniformly in the integer $L$.
\end{lemma}

\begin{proof}
Adjoin the square roots of the finitely many constituent primes, one at
a time. Inductively, the products of the previously adjoined radicals
form a basis, and independent sign changes act on this basis by distinct
characters. If the square root of the next prime $p$ belonged to the
previous field, each sign change would send it to itself or its negative,
since its square is rational. It would therefore be a simultaneous
eigenvector. The distinct characters show that it must be a rational
multiple of one basis product. Squaring contradicts the odd valuation at
the new prime $p$. Thus the extension doubles, the sign changes extend,
and the induction continues. Distinct squarefree radicals correspond to
distinct basis products, proving the independence.

For a nonzero integer vector $m$, the number
$\alpha=\sum_i m_i\sqrt{d_i}$ is not an integer. The geometric-sum
bound gives
\[
 \left|\frac1H\sum_{n=L+1}^{L+H}e(n\alpha)\right|
 \le\min\left(1,\frac1{2H\|\alpha\|}\right),
\]
independently of $L$. Hence \eqref{eq:torus-average} holds for each
torus character, then for trigonometric polynomials, and finally for
continuous $F$ by uniform approximation.
\end{proof}

Define the finite random variable
\begin{align*}
 Y^{[M]}&=b_M+
 \frac1\pi\sum_{\substack{d\ge2\text{ squarefree},\ j\ge1\\dj^2\le M}}
 \frac{r_2(dj^2)}{(dj^2)^{3/4}}
               \cos(2\pi jU_d-3\pi/4),\\
 b_M&=-\frac1{\pi\sqrt2}
               \sum_{j^2\le M}\frac{r_2(j^2)}{j^{3/2}}.
\end{align*}
The two-squares divisor bound shows that the series for $b$ converges
absolutely. At each fixed $d$, it also proves absolute uniform
convergence of \eqref{eq:block}, so $G_d$ is continuous and has mean
zero. Distinct positive harmonics in one coordinate are orthogonal,
and different coordinates are independent. Therefore
\begin{equation}\label{eq:random-norm}
 \|Y-Y^{[M]}\|_{L^2}^2
  =(b-b_M)^2+
     \frac1{2\pi^2}
       \sum_{\substack{k>M\\k\text{ not a square}}}
                       \frac{r_2(k)^2}{k^{3/2}}
   \longrightarrow0.
\end{equation}
This constructs \eqref{eq:random-law} as an $L^2$ limit and proves
\eqref{eq:moments}. In particular, $Y$ is integrable and $b<0$,
since each term of \eqref{eq:mean} is nonnegative and the first is
positive.

\begin{proof}[Proof of the convergence assertions in Theorem~\ref{thm:law}]
Fix $M$. By Lemma~\ref{lem:radicals}, the empirical law of the finite
sum $Y_n^{[M]}$ converges to the law of $Y^{[M]}$, uniformly in the
starting point of any interval whose length tends to infinity. This
holds for every continuous test on the compact range of that finite
sum, and in particular for its square.

For a fixed Lipschitz function $\varphi$ with Lipschitz constant $L$,
\begin{align*}
 \left|\frac1H\sum_{n\in J}\varphi(Y_n)-\E\varphi(Y)\right|
 &\le L\|Y-Y^{[M]}\|_{2,J}
     +L\|Y-Y^{[M]}\|_{L^2}\\
 &\quad+\left|\frac1H\sum_{n\in J}\varphi(Y_n^{[M]})
                      -\E\varphi(Y^{[M]})\right|.
\end{align*}
The empirical norm in the first term is that of the two sequences;
the norm in the second is that of the random variables. The last term
tends to zero uniformly in $J$ at fixed $M$. Apply
Proposition~\ref{prop:approximation} and
\eqref{eq:random-norm}, in that order, to prove
\eqref{eq:lipschitz-limit}. The expectations exist because a
Lipschitz function grows at most linearly and $Y\in L^2$.

For the second moments, the triangle inequality gives
\begin{align*}
 \bigl|\|Y\|_{2,J}-\|Y\|_{L^2}\bigr|
 &\le\|Y-Y^{[M]}\|_{2,J}
       +\|Y-Y^{[M]}\|_{L^2}\\
 &\quad+\bigl|\|Y^{[M]}\|_{2,J}
                      -\|Y^{[M]}\|_{L^2}\bigr|.
\end{align*}
The same two limits show convergence of the norms, uniformly in $J$.
Their squares therefore converge as well, proving
\eqref{eq:second-limit}.

Convergence for bounded Lipschitz tests already implies weak
convergence. More explicitly, the uniformly bounded second moments
give a uniform tail bound by Chebyshev's inequality. On a fixed compact
interval, a bounded continuous test can be approximated uniformly by a
Lipschitz function. Let the approximation error tend to zero and then
let the compact interval increase. This proves the stated uniform
weak convergence. The support assertion is proved next.
\end{proof}

\begin{proposition}\label{prop:rate}
Write $L_2(T)=\log\log T$ and $L_3(T)=\log L_2(T)$.
For fixed $0<\eta<1/2$ and sufficiently large $T$, on the intervals
of Theorem~\ref{thm:law},
\[
 \sup_J\sup_{\operatorname{Lip}(f)\le1}
 \left|H^{-1}\sum_{n\in J} f(Y_n)-\E f(Y)\right|
   \ll_\eta \frac{L_3(T)^{1/4}}{L_2(T)^{3/4}}.
\]
The quadratic test, which is not globally Lipschitz, satisfies the
separate power estimate
\begin{equation}\label{eq:quadratic-rate}
 \left|H^{-1}\sum_{n\in J}Y_n^2-\E Y^2\right|
 \ll_\epsilon T^\epsilon\left(H^{-1/9}+T^{1/6}H^{-1/3}\right).
\end{equation}
\end{proposition}

Lamzouri \cite[preprint, Proposition~2.2, (2.2)]{Lamzouri} bounds
the moments of the truncated random circle blocks by the order
used below. His Proposition~3.1 compares moments for continuous
sampling. Here geometric sums replace integrals, nonzero integer
frequencies must be retained, and the error is uniform over
the unit Lipschitz ball on moving integer intervals.

\begin{proof}
Subtract $f(0)$. Set $m=\lfloor L_2(T)/(4\log 2)\rfloor$ and
$M=m^4$. Denote the finite sums on the integer interval and on the
random torus by $F_n=Y_n^{[M]}$ and $F=Y^{[M]}$, respectively.
In \eqref{eq:tail-bound} choose the divisor exponent $e$ positive
and less than both $1/32$ and $\eta/(8(1+\eta))$. Restoring the
unsmoothed coefficients up to $M$ costs $O(\lambda M^{3/4+e})$,
since $|1-\widehat\rho_0(t)|\ll |t|$. The shell error
\eqref{eq:annulus-error}, the transform remainder and the
off-diagonal term are power-small in $T$. Thus truncation in the
empirical mean costs $O_\eta(M^{-1/4+e}+T^{-a})$ for some $a>0$.
The random truncation cost is also $O_e(M^{-1/4+e})$ by
\eqref{eq:random-norm}, including the deterministic square tail.
Together these errors are $O_\eta(m^{-7/8})$.

We first compare powers. For $1\le j\le 2m$, a term in the
exponential expansion of $F_n^j$ has frequency
$\beta=\sum_{i=1}^j\pm\sqrt{k_i}$, with $k_i\le M$. If $\beta$
is integral, Lemma~\ref{lem:radicals} says that all nonsquare
radicals cancel after squarefree grouping. Such a term has the
same empirical and torus mean, including its constant phase.
Otherwise $\beta$ minus its nearest integer is a nonzero algebraic
integer in a field of degree at most $2^j$: only the $j$ radicals
in that term need be adjoined. Every conjugate of the difference
from the nearest integer has modulus at most
$Cj\sqrt M$, so its nonzero integral norm bounds
$\|\beta\|$ below by $(Cj\sqrt M)^{-2^j}$. The total absolute
coefficient mass before raising to a power is $O(M^{1/4})$ by
$\sum_{k\le y}r_2(k)\ll y$ and partial summation. Geometric
summation for each nonconstant character therefore gives
\[
 \left|H^{-1}\sum_{n\in J}F_n^j-\E F^j\right|
 \ll \frac{(C M^{1/4})^j(Cj\sqrt M)^{2^j}}{H}
 \ll T^{-1/3}.
\]
The last inequality is uniform in $j\le2m$ because
$2^{2m}\le\sqrt{\log T}$, $M=m^4$ and $H\ge T^{1/2+\eta}$.

We give a short derivation of the required random tail bound. The supremum of
the $d$-th truncated block is at most $B_d=C r_2(d)d^{-3/4}$.
Indeed \eqref{eq:two-squares} gives
$r_2(dj^2)\le r_2(d)\tau(j^2)$ for squarefree $d$, including
when both sides vanish, and $\sum_j\tau(j^2)j^{-3/2}<\infty$.
For $D\ge2$,
\[
 \sum_{d\le D}B_d\ll D^{1/4},\qquad
 \sum_{d>D}B_d^2\ll D^{-1/2}\log(2D),
\]
where both sums are over squarefree $d$. For the first bound use
$\sum_{n\le y}r_2(n)\ll y$. For the second write $g(n)=r_2(n)/4$.
By \eqref{eq:two-squares}, $g$ is nonnegative and multiplicative,
and $g(p)\in\{0,1,2\}$ for every prime. At squarefree $d$ this gives
\[
   g(d)^2\le(g*g)(d)=\prod_{p\mid d}2g(p).
\]
Since $\sum_{ab\le y}g(a)g(b)\ll y\sum_{a\le y}g(a)/a
\ll y\log(2y)$, partial summation proves the second bound.
All blocks with $d>1$ are independent and centered.
For a centered $|G|\le B$, convexity bounds $\E e^{sG}$ by
$\cosh(sB)\le e^{s^2B^2/2}$. Multiplication, exponential Markov
and integration of the resulting Gaussian tail bound the $L^q$
norm of the sum over $d>D$ by
$C\sqrt{q\sum_{d>D} B_d^2}$. Take $D=q\log(2q)$ and bound
the remaining blocks absolutely, including the bounded square block.
Uniformly in $M$, for $q\ge2$ this proves
\[
 \|F\|_q\ll \bigl(q\log(2q)\bigr)^{1/4}.
\]
At $q=2m$ the very same bound holds on every empirical interval,
by the even-power comparison just proved.

Choose $A=C_*\bigl(m\log(2m)\bigr)^{1/4}$, with a sufficiently large
absolute $C_*$. There is a polynomial $Q$ of degree at most $m$
approximating $f(As)/A$ for $|s|\le1$ with uniform error $O(1/m)$,
whose sum of absolute monomial coefficients is at most $C^m$ with
an absolute $C$. For clarity, convolve the even unit Lipschitz
function $f(A\cos\theta)/A$ with the normalized fourth power of
$\sin(\ell\theta/2)/\sin(\theta/2)$, $\ell=\lfloor m/2\rfloor$,
on the circle. Its normalizing integral is comparable to $\ell^3$
by the bounds near $0$ and $\min(\ell,C/|\theta|)$ on
$[-\pi,\pi]$. Its normalized first absolute moment is $O(1/\ell)$
by integrating the same bound. The result is an even trigonometric
polynomial of degree at most $2\ell-2$, with cosine coefficients
bounded by two. Writing $\cos(j\theta)$ as the $j$th Chebyshev
polynomial in $s=\cos\theta$, the three-term recurrence bounds its
monomial coefficient sum by $3^j$. This gives the stated $Q$.

Apply this approximation under both measures. For either finite
random variable $X$ ($F$ or the uniformly sampled $F_n$), choose
$C_*$ so that $C^m\E(|X|/A)^{2m}\le e^{-m}$. On $|X|>A$ both
$|f(X)|$ and $A|Q(X/A)|$ are bounded by
$A C^m(|X|/A)^{2m}$. On $|X|\le A$ their difference is $O(A/m)$.
The two expectations of $A Q(X/A)$ differ by at most
$O(AC^m T^{-1/3})$ from the power comparisons (here $A\ge1$).
Adding the truncation errors gives $O_\eta(A/m+m^{-7/8})$,
which is the stated rate, with constants independent of $f$ and $J$.

For \eqref{eq:quadratic-rate} choose instead
$M=\lfloor H^{4/9}\rfloor$ and $\lambda=(TH)^{-1/3}$.
In the proof of \eqref{eq:tail-bound} the normalized shell error is
$O_\epsilon(T^{-1/2+\epsilon}+T^{1/2+\epsilon}\lambda)$, and
unsmoothing the coefficients through $M$ costs
$O_\epsilon(\lambda M^{3/4+\epsilon})$. The far-frequency bound there
is $O_\epsilon(T^\epsilon(M^{-1/4}
+\lambda^{-1/2}H^{-1/2}))$, on decreasing the auxiliary divisor
exponent. Thus the empirical $L^2$ truncation costs at most the
right side of \eqref{eq:quadratic-rate}; the random cost is
$O_\epsilon(M^{-1/4+\epsilon})$ by \eqref{eq:random-norm}.
For $j=2$ the field degree in the power comparison is at most four:
in the nonzero norm only \emph{three other} conjugates are needed.
Every nonintegral phase consequently has distance at least
$cM^{-3/2}$ from the integers. The squared coefficient mass in the
expansion, meaning $(\sum |a_k|)^2$, is $O(M^{1/2})$.
The finite second moments then differ by $O(M^2/H)=O(H^{-1/9})$.
In particular both finite $L^2$ norms are bounded. Since
$H\ge T^{1/2+\eta}$, choosing the auxiliary exponent sufficiently
small also bounds the untruncated norms. Cauchy's inequality now
transfers the truncation errors to second moments and proves
\eqref{eq:quadratic-rate}.
\end{proof}

\begin{corollary}\label{cor:polylog-window}
Fix $\nu>7/2$. For an integer interval $J\subset[T,2T]$ of length
$H$, put $D=H/(\sqrt T(\log T)^\nu)$. Uniformly for $D\ge1$,
\begin{align*}
 \sup_{\operatorname{Lip}(f)\le1}
 \big|H^{-1}\textstyle\sum_{n\in J}f(Y_n)-\E f(Y)\big|
 &\ll_\nu L_3(T)^{1/4}L_2(T)^{-3/4}+D^{-1/3},\\
 \big|H^{-1}\textstyle\sum_{n\in J}Y_n^2-\E Y^2\big|
 &\ll_\nu H^{-1/10}+D^{-1/3}.
\end{align*}
In particular, both comparisons tend to zero if $D\to\infty$.
We make no assertion at $\nu=7/2$.
\end{corollary}

\begin{proof}
Write $g(k)=r_2(k)/4$. For each fixed real $v\ge1$, Shiu's
short-interval theorem \cite[Theorem~1]{Shiu} gives
\begin{equation}\label{eq:shiu-disk}
 \sum_{X-V<k\le X}g(k)^v\ll_v V(\log X)^{2^{v-1}-1}
       \qquad (X^{1/7}\le V\le X).
\end{equation}
Indeed write $k=2^a u$ with $u$ odd. If $2^a\le X^{1/32}$,
the interval for $u$ has length $V/2^a>(X/2^a)^{1/12}$
for large $X$. Apply the theorem in the class $1\bmod2$ to
the nonnegative multiplicative function $g^v$. It satisfies
$g(2^a)=1$, $g(p^j)^v\le2^{jv}$ and $g(k)^v\ll_{v,\epsilon} k^\epsilon$.
At odd primes $g(p)$ is $2$ for $p\equiv1\bmod4$ and zero otherwise.
The Euler factor in Shiu's bound is therefore
$\exp(2^v\sum_{p\le X,\ p\equiv1\bmod4}1/p)\ll_v
 (\log X)^{2^{v-1}}$ by Mertens' theorem in the fixed progression;
the denominator contributes $1/\log X$. Sum the resulting $V/2^a$
bounds. The remaining integers share a common power of two exceeding
$X^{1/32}$ and contribute $O_v((1+VX^{-1/32})X^{1/64})=O_v(V)$.

In a dyadic block $K\le k<2K$ first omit squares. Divide the
circle into $K$ equal bins and write $n_i$ for the count and $s_i$
for the sum of $r_2(k)$ in bin $i$, according to $\sqrt k\bmod1$.
For $1<p<2$, El-Baz--Marklof--Vinogradov
\cite[Theorem~3]{EMV} give
\[
 \sum_i n_i^{p+1}\ll_p K.
\]
Indeed, for every center in bin $i$ all its points lie in the window
of radius $1/K$ about that center. This is contained in a window of
fixed rescaled length for their nonsquare sequence through $2K$;
integrate over the center and use $p+1<3$. The square pile must not
be included in this application. With $q=p/(p-1)$, Cauchy's
inequality within each bin followed by H\"older's inequality gives
\begin{align*}
 \sum_i s_i^2&\le\sum_k n_{i(k)}r_2(k)^2\\
 &\le \Big(\sum_i n_i^{p+1}\Big)^{1/p}
        \Big(\sum_{k<2K}r_2(k)^{2q}\Big)^{1/q}
 \ll_p K\log^{(2^{2q-1}-1)/q}(2K).
\end{align*}
Here $i(k)$ is the bin of the nonsquare $k$ in the first sum;
the second factor uses \eqref{eq:shiu-disk}. As $p\uparrow2$ the
logarithmic exponent tends to $7/2$, so choose $p$ fixed in terms of
$\nu$ to obtain $\sum_i s_i^2\ll_\nu K\log^\nu(2K)$. Pairs at distance
at most $\delta$ occur in $O(1+\delta K)$ cyclic bin shifts, each
of weighted mass at most $\sum_i s_i^2$.

For a block with $|a_k|\le K^{-3/4}r_2(k)$, majorize its squared
empirical norm using nonnegative triangular weights
\[
 w_n=H^{-2}(\boldsymbol1_{[-H,H]}*\boldsymbol1_{[-H,H]})(n-L),
\]
where the convolution is on $\Z$ and $L$ is any point of $J$.
Then $w_n\ge1/H$ on $J$, and its Fourier sum has modulus at most
$C(1+H\|\alpha\|)^{-2}$, by the squared geometric sum.
Expand the block norm against this majorant. Summing the weighted
pair bound at distances $\ll 2^j/H$ costs
$O_\nu(K\log^\nu(2K)(1+K/H))$: both dyadic series converge because
the kernel costs $O(2^{-2j})$. The block's empirical norm is thus
\[
 \ll_\nu\log^{\nu/2}(2K)\left[K^{-1/4}+K^{1/4}H^{-1/2}\right].
\]

Take $\lambda=T^{-1/2}D^{-1/3}$ in Section~\ref{sec:approximation}.
Since $H\le T+1$, $D\ll\sqrt T$; the smoothing shell is enclosed in
an interval ending at $X\asymp T^2$ with length
$V\asymp T\lambda\gg T^{1/3}>X^{1/7}$, including both endpoints.
By \eqref{eq:shiu-disk} with $v=1$, its normalized cost is
$O(\sqrt T\lambda)=O(D^{-1/3})$. Multiply the preceding block bound
by $(1+\lambda\sqrt K)^{-10}$ using \eqref{eq:rho-decay} and sum
over dyadic $K\gtrsim M$. The decreasing term costs
$O_\nu(M^{-1/4}\log^{\nu/2}(2M))$; the other geometric sum, split at
$K=\lambda^{-2}$, costs
$O_\nu((\log T)^{\nu/2}(H\lambda)^{-1/2})=O_\nu(D^{-1/3})$.
The square terms omitted for $k>M$ cost $O_\epsilon(M^{-1/4+\epsilon})$
pointwise, by $r_2(j^2)\ll_\epsilon j^\epsilon$ and absolute
summation. Removing the smoothing on $k\le M$ costs
$O(\lambda M^{3/4})$ by $\sum_{k\le y}r_2(k)\ll y$;
the normalized transform remainder is $O(1/T)$.

For Lipschitz tests take $m$ as in Proposition~\ref{prop:rate} and
$M=m^8$. The empirical truncation costs $O_\nu(1/m+D^{-1/3})$,
and \eqref{eq:random-norm} bounds the random truncation by $O(1/m)$.
In the power comparison $j\le2m$ the logarithm of the numerator
remains $O(m\log m+2^{2m}\log(2m))=o(\log T)$, while $H\ge\sqrt T$.
The same moment bound and polynomial approximation apply.
For the quadratic test choose $M=\lfloor H^{4/9}\rfloor$.
The finite second moments differ by $O(M^2/H)=O(H^{-1/9})$.
The restoration cost $\lambda M^{3/4}\ll H^{-1/6}$ and the
empirical and random truncations together cost
$O_\nu(H^{-1/10}+D^{-1/3})$, taking the auxiliary divisor exponent
small. Both norms are bounded; Cauchy's inequality finishes the proof.
\end{proof}

\section{The support and the averaged positive part}\label{sec:consequences}

The negative constant $b$ does not determine the sign of the limiting
variable. We show this by changing the distribution of only finitely
many of its independent coordinates.

\begin{proposition}\label{prop:support}
For every real $A>0$,
\[
 \Pp(Y>A)>0,\qquad \Pp(Y<-A)>0.
\]
Consequently $0<\E(Y_+)<\infty$.
\end{proposition}

\begin{proof}
For a squarefree $d\ge2$, orthogonality gives
\begin{equation}\label{eq:tilt-mean}
 \int_0^1G_d(u)\bigl(1\pm\cos(2\pi u-3\pi/4)\bigr)\,du
      =\pm\frac{r_2(d)}{2\pi d^{3/4}}.
\end{equation}
Both factors in parentheses are nonnegative probability densities.
We claim that
\begin{equation}\label{eq:divergent-mass}
 \sum_{\substack{d\ge2\\d\text{ squarefree}}}
                 \frac{r_2(d)}{d^{3/4}}=\infty.
\end{equation}
The primewise form of \eqref{eq:two-squares} gives
\begin{equation}\label{eq:block-divisor}
 r_2(dj^2)\le r_2(d)\tau(j^2)
 \qquad(d\text{ squarefree}),
\end{equation}
where $\tau$ is the positive divisor function. Indeed, at a split prime
with exponent $a$ in $j$, the factor is $2a+1$ if the prime is absent
from $d$, and $2a+2\le2(2a+1)$ if it is present. An inert prime
present in $d$ makes both sides zero; all other inert and ramified
factors give no obstruction. The divisor bound implies
$\sum_j\tau(j^2)j^{-3/2}<\infty$.

If the sum in \eqref{eq:divergent-mass} were finite, including its
single $d=1$ term and using \eqref{eq:block-divisor} would give
\[
 \sum_{k\ge1}\frac{r_2(k)}{k^{3/4}}
 =\sum_{\substack{d\ge1\\d\text{ squarefree}}}
     \frac1{d^{3/4}}\sum_{j\ge1}\frac{r_2(dj^2)}{j^{3/2}}
 <\infty.
\]
This is impossible. An inscribed square in the disk of radius
$\sqrt B$ gives $\sum_{k\le B}r_2(k)\gg B$, and hence the
partial sum of the displayed series is $\gg B^{1/4}$. This proves
\eqref{eq:divergent-mass}.

Choose a finite set $\mathcal D$ of squarefree integers $d\ge2$ and
multiply the product probability measure by the density
\[
 Q_+=\prod_{d\in\mathcal D}
       \bigl(1+\cos(2\pi U_d-3\pi/4)\bigr).
\]
This is a bounded nonnegative density of total mass one. Since $Y$ is
an $L^2$ limit, its expectation against this density is obtained by
passing to the limit in the finite sums. Independence leaves all
unchanged coordinates with mean zero, and \eqref{eq:tilt-mean} gives
\[
 \E(YQ_+)=b+\sum_{d\in\mathcal D}
                         \frac{r_2(d)}{2\pi d^{3/4}}.
\]
By \eqref{eq:divergent-mass}, the right side can exceed any prescribed
$A$. If $Y\le A$ almost surely under the original measure, its
expectation under this absolutely continuous probability measure could
not exceed $A$. Thus $\Pp(Y>A)>0$. Using the product of the
negative-sign densities similarly proves $\Pp(Y<-A)>0$.
The positive part has finite expectation because $Y\in L^2$, and
that expectation is strictly positive by the positive-tail assertion.
\end{proof}

There is a second way to obtain the support assertion once the law has
been identified. By \cite[Theorem~3.6 and the corollary to
Theorems~4.1--4.2]{BCDL}, the continuous-radius model for the
origin-centered disk has a density extending to an entire function.
As a nonzero probability density it cannot vanish on a real
half-line, so it has unbounded support in each direction. Couple its
squarefree coordinates with ours. For $d>1$ they agree; the sole
difference replaces the bounded function $G_1(U_1)$ (defined by the
same series as \eqref{eq:block} at $d=1$) by $G_1(0)=b$. Adding
a bounded variable cannot destroy an unbounded tail in either
direction. Proposition~\ref{prop:support} gives a direct proof requiring
no density theorem.

The same bounded coupling transfers much more than unbounded support.
Write $X$ for the continuous law and $D=\sup_{u\in[0,1]}|G_1(u)-b|$,
so $|X-Y|\le D$ in this coupling. Lamzouri's quantitative comparison
and two-sided tails \cite[preprint, Theorems~1.5--1.6 and (1.7)]{Lamzouri}
imply, on first sending the continuous sampling range to infinity
at fixed $v$, that
\[
 -\log\Pp(\pm X>v)\asymp v^4(\log v)^{-3(2^{1/3}-1)}
 \qquad(v\to\infty)
\]
for either fixed sign. The continuous law has no atoms. Sandwiching
the frozen tail between the corresponding tails at $v+D$ and $v-D$
gives precisely the same order for $-\log\Pp(\pm Y>v)$. This is
a consequence of the earlier continuous theorem once the frozen law
has been identified: that coupling alone does not transfer a pointwise density bound
or a growing-threshold estimate on finite integer intervals.

There is also a direct antecedent for this implication in the
integer-phase model itself. At $a=1$ the proof of
\cite[Appendix~B, Lemma~5]{Bartosiak} bounds the characteristic
function of $Y$ for large $|t|$ by
$\exp(-c|t|^{4/3}/\log |t|)$. Indeed, its choice
$Q\asymp |t|^{4/3}$ gives this exponent in the displayed bound
$\exp(-ct^2Q^{-1/2}/\log Q)$. The paper states boundedness of
the density; the displayed decay also makes its Fourier inversion
absolutely and locally uniformly convergent for complex arguments,
including after every differentiation. The density is thus entire
and not identically zero, which again excludes a missing half-line.
This argument and the previous one are alternatives to the finite
tilts, not additional hypotheses on the circle error.

The support statement also transfers without any assumption about atoms
of the limiting law. For each fixed $A$, choose $\delta>0$ such that
$\Pp(Y\ge A+\delta)>0$, and a bounded Lipschitz function which is
zero on $(-\infty,A]$, lies between zero and one, and equals one on
$[A+\delta,\infty)$. Theorem~\ref{thm:law} shows that the proportion
of $n\in J$ with $E(n)>A\sqrt n$ has a positive lower limit,
uniformly over the allowed $J$. The analogous negative statement holds
as well. The lower bound here may depend on $A$; no lower bound uniform
in the threshold is asserted. If one also uses the atom-free density consequence
above, the proportions themselves converge uniformly in $J$, for each
fixed $A$, to $\Pp(Y>A)$ and $\Pp(Y<-A)$ respectively. This follows
by squeezing the indicators between bounded Lipschitz tests differing
only on a shrinking interval about the relevant threshold.

\begin{proof}[Proof of Corollary~\ref{cor:positive}]
Put $\mu=\E(Y_+)$. Theorem~\ref{thm:law}, applied to $x_+$,
gives the mean $\mu$ on consecutive dyadic intervals. Subdivide
$[1,N]$ into such intervals from its upper end. Given $\epsilon>0$,
all sufficiently large intervals have mean within $\epsilon$ of
$\mu$, uniformly in their location. Their total error is at most
$\epsilon N$, and the remaining initial segment is bounded independently
of $N$. Consequently
\begin{equation}\label{eq:global-positive}
 A(x):=\sum_{1\le n\le x}(Y_n)_+=\mu x+o(x).
\end{equation}
The same argument with the Lipschitz test $x$ gives
$\sum_{n\le x}Y_n=bx+o(x)$.

Partial summation now yields
\begin{align*}
 \sum_{n\le N}E(n)_+
   &=\sqrt N A(N)-\int_1^N\frac{A(t)}{2\sqrt t}\,dt\\
   &=\frac23\mu N^{3/2}+o(N^{3/2}).
\end{align*}
For the error integral, split at a fixed large point where the
$o(t)$ in \eqref{eq:global-positive} is at most $\epsilon t$;
the initial contribution is fixed and the remaining one is
$O(\epsilon N^{3/2})$. The signed calculation is identical, with
$\mu$ replaced by $b$. Proposition~\ref{prop:support} proves the
strict positivity and finiteness required for the asymptotic sign
in \eqref{eq:positive-asymptotic}.

For the quantitative positive-part error, use
Proposition~\ref{prop:rate} with $\eta=1/4$ on the consecutive
dyads below each real endpoint $x$, down to $\sqrt x$.
Their total unweighted error is
$O(x(\log\log\log x)^{1/4}/(\log\log x)^{3/4})$.
On the initial segment $Y_n=O(\sqrt n)$ by the unit-square
comparison below, so its cost is $O(x^{3/4})$.
Partial summation gives the asserted rate, splitting the integral at
$\sqrt N$. This estimate does not provide a practical onset.

For the signed mean no approximation to a nonlinear test is needed.
We give the stronger conclusion directly from the truncation of
\cite[Theorem~5]{Popov} quoted in Section~\ref{sec:approximation}.
On a consecutive interval $J\subset[T,2T]$ of $H$ integers choose
$L=\lceil (H\sqrt T)^{4/3}\rceil$. Terms with square $k$ in
\eqref{eq:finite-sum} give $b+O_\epsilon(L^{-1/4+\epsilon})$.
On every dyadic block,
\[
 \sum_{\substack{K\le k<2K\\k\text{ not a square}}}
          \frac1{\|\sqrt k\|}\ll K\log(2K).
\]
Indeed, write $k=a^2+u$ with $a$ nearest to $\sqrt k$.
There are $O(\sqrt K)$ choices for $a$,
$1\le|u|\ll\sqrt K$, and
$1/\|\sqrt k\|=(a+\sqrt k)/|u|$.
The geometric sum, the divisor bound, and summation over these
blocks bound the nonsquare part of the average by
$O_\epsilon(L^{1/4+\epsilon}/H)$. Together with the two terms in
Popov's normalized remainder this gives, after reducing the
auxiliary divisor exponent,
\[
 \left|\frac1H\sum_{n\in J}Y_n-b\right|
       \ll_\epsilon T^{1/6+\epsilon} H^{-2/3}.
\]
Here $H\le T+1$ implies $L\ll T^2$ and the square tail is no
larger than this bound. In particular the signed mean converges
even for $H\ge T^{1/4+\eta}$ at fixed $\eta>0$; no such shorter
range for the whole law is asserted. On full dyads, summation gives
$\sum_{n\le x}Y_n=bx+O_\epsilon(x^{1/2+\epsilon})$.
Partial summation gives the claimed $O_\epsilon(N^\epsilon)$
in the signed average. This is a first-moment consequence of
classical truncation, not a replacement for the positive-part argument.

The boundary of the disk at radius $n$ has $r_2(n^2)$ lattice points.
For every $\epsilon>0$, this is $O_\epsilon(n^\epsilon)$, after
renaming the divisor exponent. Excluding boundary points or assigning
them weight $1/2$ therefore changes either average in the corollary by
$O_\epsilon(N^\epsilon)=o(\sqrt N)$ when $\epsilon<1/2$;
for the positive part use $|x_+-y_+|\le|x-y|$.
The difference between the closed- and open-disk \emph{signed}
averages is more precisely $(4/\pi)\log N+O(1)$, since it is exactly
$N^{-1}\sum_{n\le N}r_2(n^2)$, the classical count of Pythagorean
triples with signs and order. See \cite[(1), (3)]{NowakRecknagel}
for both its sharper asymptotic and its Dirichlet series. This
difference does not identify the secondary term for either boundary
convention separately.
Finally, changing $n\le N$ to $n<N$ affects no leading term.
Indeed, the union of unit squares centered at the lattice points in a
disk lies between disks whose radii differ from $n$ by an absolute
constant. Comparing areas gives $E(n)=O(n)$, so a single terminal
summand changes the average by $O(1)$. Finitely many initial radii are
likewise immaterial.
\end{proof}

For comparison, the frozen \emph{signed} mean is particularly simple.
Writing $s=3/2$ and $\beta(s)=\sum_{j\ge0}(-1)^j(2j+1)^{-s}$,
the Euler factors of $\sum_{j\ge1}(r_2(j^2)/4)j^{-s}$ are
$(1+z)/(1-z)^2$ at split primes and $(1-z)^{-1}$ at all other
primes, where $z=p^{-s}$. Thus
\[
 b=-\frac{4\zeta(s)^2\beta(s)}
 {\pi\sqrt2\,(1+2^{-s})\zeta(2s)}.
\]
This evaluates the bias, not the positive-error coefficient:
$(2/3)(\E Y)_+=0$ whereas $(2/3)\E(Y_+)>0$.

There is a check on the normalization of the positive coefficient
which does not require a density. Write $\Phi_Y(t)=\E\exp(itY)$,
with $t$ in radians. From $y_+=(y+|y|)/2$ and
$\int_0^\infty(1-\cos(ty))\,dt/t^2=\pi|y|/2$, Tonelli's theorem
gives
\[
 \frac23\E(Y_+)=\frac b3+
   \frac{2}{3\pi}\int_0^\infty\frac{1-\Re\Phi_Y(t)}{t^2}\,dt .
\]
Near zero the integrand is bounded by $\E(Y^2)/2$; from $L$ to
infinity its integral is at most $2/L$. On $[\delta,L]$ one may replace
$Y$ in $\Phi_Y$ by $Y^{[M]}$ with integral error at most
$\|Y-Y^{[M]}\|_2\log(L/\delta)$ by \eqref{eq:random-norm}.
This identity involves the full law, unlike the signed mean above.

The assertions concern the fixed disk centered at the origin. The
mean-square argument retains its specified interval length, and the
positive-density conclusions use a fixed multiple of $\sqrt n$.
They are compatible with a conjectural pointwise bound of order
$n^{1/2+\epsilon}$ for every $\epsilon>0$.

\section*{Use of AI}
This manuscript is primarily AI-generated, arising from mathematical
research investigations directed by the author. OpenAI's GPT-6 Pro was
used in earlier manuscript preparation, and GPT-6.2 Astra was used in
further literature review and revision.
\bibliographystyle{amsplain}
\bibliography{references}
\end{document}